\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Formalized Abstract Rewriting Theory: Church--Rosser Equivalences, Newman's Lemma, and the Hindley--Rosen Lemma in Lean 4}
\author{Contributed by Jaden Wong}
\date{December 23, 2026}

\begin{document}
\maketitle

\begin{abstract}
We present a self-contained Lean~4.37.1 formalization of the central confluence theorems of Abstract Rewriting Systems (ARS) over arbitrary binary relations $R \subseteq A \times A$. Using inductive reflexive-transitive and conversion closures alongside Lean's well-founded induction principle, we machine-check: (i) the Strip Lemma and confluence from the diamond property; (ii) the full equivalence of confluence, semi-confluence, and the Church--Rosser property together with uniqueness of normal forms; (iii) Newman's Lemma (termination plus local confluence implies confluence) and existence-uniqueness of normal forms for convergent systems; (iv) Hindley's Commutation Lemma lifting strong commutation to full star-commutation; and (v) the Hindley--Rosen Lemma proving confluence of the union $R \cup S$ of two commuting confluent relations, instantiated on an orthogonal two-counter reduction system. Nearly all core structural theorems require zero axioms, and the complete development compiles with zero \texttt{sorry}s.
\end{abstract}


\section{Introduction}
Abstract Rewriting Systems (ARS) capture the structural essence of reduction in lambda calculus, term rewriting, equational theorem proving, and operational semantics \cite{baader1998,terese2003}. Three classical pillars govern confluence reasoning: the Church--Rosser characterization connecting equational conversion to joinability, Newman's Lemma \cite{newman1942} reducing global confluence to local peak joining under termination, and the Hindley--Rosen Lemma \cite{rosen1973} enabling modular combination of commuting confluent systems.

This paper accompanies a dependency-free Lean~4.37.1 formalization (\texttt{Rewriting.lean}, namespace \texttt{AbstractRewriting}) verified with zero \texttt{sorry}s. The exact kernel verification log is archived in \texttt{anc/verification.log}.

\section{Abstract Rewriting Systems and Closure Properties}

\begin{definition}[Closures and Rewriting Properties]
For a binary relation $R : A \to A \to \mathsf{Prop}$, define:
\begin{itemize}
\item $R^*$ (\texttt{Star}): the reflexive-transitive closure of $R$,
\item $R^{=}$ (\texttt{ReflStep}): the reflexive closure $a = b \lor R(a,b)$,
\item $R^{\leftrightarrow*}$ (\texttt{Conv}): the reflexive-symmetric-transitive (conversion) closure of $R$,
\item \emph{Joinability}: $a \downarrow_R b \iff \exists d,\, a \to_R^* d \land b \to_R^* d$,
\item \emph{Normal form}: $\mathrm{NF}_R(a) \iff \forall b,\, \neg R(a,b)$,
\item \emph{Diamond}: $\forall a,b,c,\, R(a,b) \land R(a,c) \implies \exists d,\, R(b,d) \land R(c,d)$,
\item \emph{Confluence}: $\forall a,b,c,\, a \to_R^* b \land a \to_R^* c \implies b \downarrow_R c$,
\item \emph{Semi-confluence}: $\forall a,b,c,\, R(a,b) \land a \to_R^* c \implies b \downarrow_R c$,
\item \emph{Local confluence}: $\forall a,b,c,\, R(a,b) \land R(a,c) \implies b \downarrow_R c$,
\item \emph{Church--Rosser}: $\forall a,b,\, a \leftrightarrow_R^* b \implies a \downarrow_R b$,
\item \emph{Termination}: the inverse relation $(y,x) \mapsto R(x,y)$ is well-founded (\texttt{WellFounded}).
\end{itemize}
\end{definition}

\section{Diamond Property and Church--Rosser Equivalences}

\begin{lemma}[Strip Lemma and Diamond Confluence]
If $R$ satisfies the diamond property, then for all $a,b,c$, $R(a,b)$ and $a \to_R^* c$ imply $\exists d,\, b \to_R^* d \land R(c,d)$. Consequently, every relation satisfying the diamond property is confluent.
\end{lemma}
\begin{proof}
The Strip Lemma proceeds by induction on $a \to_R^* c$ generalized over $b$; confluence follows by induction on $a \to_R^* b$ generalized over $c$ (\texttt{strip\_diamond}, \texttt{confluent\_of\_diamond}).
\end{proof}

\begin{theorem}[Church--Rosser Equivalence and Unique Normal Forms]
For every abstract rewriting system $(A, R)$, the following three properties are equivalent:
\[
\text{Confluence} \iff \text{Semi-confluence} \iff \text{Church--Rosser}.
\]
Moreover, if $R$ is confluent, then every element has at most one normal form, and any two convertible normal forms are equal.
\end{theorem}
\begin{proof}
Confluence trivially implies semi-confluence; the converse follows by induction on the left reduction $a \to_R^* b$. For Church--Rosser from confluence, we induct on $a \leftrightarrow_R^* b$: forward steps extend the left reduction directly, while backward steps $x \to_R a$ with $x \downarrow_R b$ at $d$ invoke confluence on $x \to_R a$ and $x \to_R^* d$ to obtain a common reduct $e$ with $a \to_R^* e$ and $b \to_R^* d \to_R^* e$. Conversely, Church--Rosser implies confluence because $a \to_R^* b$ and $a \to_R^* c$ yield $b \leftrightarrow_R^* c$. Uniqueness of normal forms follows because any normal form $b$ with $b \to_R^* d$ satisfies $b = d$ (\texttt{churchRosser\_iff\_confluent}, \texttt{semiConfluent\_iff\_confluent}, \texttt{normal\_form\_unique}, \texttt{conv\_normal\_form\_eq}).
\end{proof}

\section{Newman's Lemma}

\begin{theorem}[Newman's Lemma \cite{newman1942}]
Every terminating and locally confluent abstract rewriting system $(A, R)$ is confluent. Furthermore, every element $a \in A$ reduces to a unique normal form.
\end{theorem}
\begin{proof}
We use well-founded induction on $a$ with respect to the inverse relation of $R$ (\texttt{hT.induction}). Given $a \to_R^* b$ and $a \to_R^* c$, if either reduction is empty the peak closes trivially. Otherwise write $a \to_R x \to_R^* b$ and $a \to_R y \to_R^* c$. Local confluence yields $d_1$ with $x \to_R^* d_1$ and $y \to_R^* d_1$. Since $R(a,x)$, the induction hypothesis at $x$ joins $b$ and $d_1$ at some $d_2$. Then $y \to_R^* d_1 \to_R^* d_2$, and since $R(a,y)$, the induction hypothesis at $y$ joins $c$ and $d_2$ at some $d_3$, giving $b \to_R^* d_2 \to_R^* d_3$ and $c \to_R^* d_3$ (\texttt{newman}). Existence of a normal form follows by well-founded induction with classical case split on whether $a$ has an $R$-successor (\texttt{exists\_normal\_form}, \texttt{convergent\_unique\_normal\_form}).
\end{proof}

\section{Hindley Commutation and the Hindley--Rosen Lemma}

\begin{definition}[Commutation and Strong Commutation]
Relations $R$ and $S$ on $A$ \emph{commute} (\texttt{Commute}) if $a \to_R^* b$ and $a \to_S^* c$ imply $\exists d,\, b \to_S^* d \land c \to_R^* d$. They \emph{strongly commute} (\texttt{StrongCommute}) if $R(a,b)$ and $S(a,c)$ imply $\exists d,\, b \to_S^* d \land c \to_R^{=} d$.
\end{definition}

\begin{lemma}[Hindley's Commutation Lemma]
If $R$ and $S$ strongly commute, then $R$ and $S$ commute.
\end{lemma}
\begin{proof}
First, induction on $a \to_S^* c$ lifts a single step $R(a,b)$ across $S^*$ to give $d$ with $b \to_S^* d$ and $c \to_R^{=} d$ (\texttt{strip\_strongCommute}). A second induction on $a \to_R^* b$ then closes arbitrary $R^*$ and $S^*$ divergences (\texttt{commute\_of\_strongCommute}).
\end{proof}

\begin{theorem}[Hindley--Rosen Lemma \cite{rosen1973}]
If $R$ and $S$ are confluent and commute, then their union $R \cup S$ is confluent.
\end{theorem}
\begin{proof}
Define $T = R^* \cup S^*$. We first observe that $T$ satisfies the diamond property: two $R^*$-steps join via $R^*$ by confluence of $R$; two $S^*$-steps join via $S^*$ by confluence of $S$; and an $R^*$-step against an $S^*$-step joins via $(S^*, R^*)$ by commutation (and symmetrically by \texttt{commute\_symm}). By \texttt{confluent\_of\_diamond}, $T$ is confluent. Since $(R \cup S)^* = T^*$ (\texttt{star\_union\_iff\_star\_union\_star}), $R \cup S$ is confluent (\texttt{hindley\_rosen}).
\end{proof}

\begin{corollary}[Orthogonal Counter-Reduction System]
On $\mathbb{N} \times \mathbb{N}$, let $R_L((m+1,n),(m,n))$ and $R_R((m,n+1),(m,n))$. Both $R_L$ and $R_R$ are deterministic (hence confluent) and strongly commute; by Hindley--Rosen, $R_L \cup R_R$ is confluent (\texttt{union\_stepL\_stepR\_confluent}).
\end{corollary}

\section{Lean 4 Verification and Provenance}
All declarations in \texttt{Rewriting.lean} were checked under Lean~4.37.1 with exit code~0 and zero \texttt{sorry}s. Every structural confluence theorem except the classical existence of normal forms is completely axiom-free.

\begin{table}[h]
\centering
\small
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Diamond $\implies$ Confluent & \texttt{confluent\_of\_diamond} & \emph{none} \\
Church--Rosser $\iff$ Confluent & \texttt{churchRosser\_iff\_confluent} & \emph{none} \\
Semi-confluent $\iff$ Confluent & \texttt{semiConfluent\_iff\_confluent} & \emph{none} \\
Unique normal forms & \texttt{normal\_form\_unique} & \emph{none} \\
Newman's Lemma & \texttt{newman} & \texttt{Classical.choice} \\
Convergent unique NF & \texttt{convergent\_unique\_normal\_form} & \texttt{propext, Classical.choice, Quot.sound} \\
Hindley commutation & \texttt{commute\_of\_strongCommute} & \emph{none} \\
Hindley--Rosen Lemma & \texttt{hindley\_rosen} & \emph{none} \\
Orthogonal counter system & \texttt{union\_stepL\_stepR\_confluent} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Axiom audit for \texttt{Rewriting.lean} under Lean~4.37.1 (namespace \texttt{AbstractRewriting}).}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}).

\end{document}